\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\zz}{\mathbb Z}
\title[Character sums for cyclic arrangements]{Boundary terms and Frobenius traces for cyclic hyperplane arrangements}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
We compare two finite-field realizations of the same cyclic hyperplane period.
The toric boundary has a closed expression in elementary
symmetric functions. The projective boundary can retain the cyclic order.
Their difference gives signed Tate factors. We exhibit a discrepancy
of four times the field size for eight planes and recover the Frobenius
polynomial of the character part in two examples. A count on the
successive blowups then gives the complete zeta functions. 
For general weighted arrangements a sequence of coefficient matrices accounts for the
reduction modulo the characteristic, including nonsplit weights.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
The coefficientwise product of $d\ge2$ series
$((1-a_i z)(1-b_i z))^{-1/2}$ is invariant under permutation
of the pairs. Our question is whether a point count has the same symmetry.
We compare a singular projective double cover with the character in a
smooth product of covers. The latter carries the distinguished period.

Let $q$ be an odd prime power of characteristic $p$. Let $\chi$ be its
quadratic character, extended by zero, and take
$a_i,b_i\in\F_q^\times$ with $a_i\ne b_i$ in each pair. Set
$\epsilon_i=\chi(a_ib_i)$ and let $e_j$ be the elementary symmetric
functions of the $d$ signs. With $X_{d+1}=X_1$, write
\begin{align*}
 P_q&=\sum_{X\in\PP^{d-1}(\F_q)}
  \chi\left(\prod_{i=1}^d(X_i-a_iX_{i+1})(X_i-b_iX_{i+1})\right),\\
 T_q&=\sum_{\substack{z_i\in\F_q^\times\\\prod z_i=1}}
      \prod_i \chi((1-a_i z_i)(1-b_i z_i)).
\end{align*}
The first sum is the difference in point counts of the double cover
in the line bundle $\mathcal O(d)$ and its base. For the second model
take the closure of $\prod z_i=1$ in $(\PP^1)^d$ and its staircase
toric resolution $X_d$ of Section~\ref{toric}. Define $C_q$ by summing
the same product of characters over $X_d(\F_q)$, evaluating a factor at
zero by $1$ and at infinity by $\epsilon_i$. These are the values of
the homogenized quadratics, independent of the choice of representatives.

\begin{introtheorem}\label{A}
Put $M_i=\left(\begin{smallmatrix}0&(q-1)\epsilon_i\\1&-1-\epsilon_i\end{smallmatrix}\right)$.
For every such collection one has
\begin{align}
 P_q-T_q&=\frac{\tr(M_1\cdots M_d)-\prod_i(-1-\epsilon_i)}{q-1},
 \label{PM}\\
 C_q-T_q&=(-1)^d\sum_{k=0}^{\lfloor(d-2)/2\rfloor}
      q^k \sum_{j=k+1}^{d-k-1}e_j . \label{CM}
\end{align}
Their difference belongs to $q\zz$. Over extensions, $P_{q^r}-C_{q^r}$
is an integral linear combination of $(\pm q^j)^r$ with $j\ge1$.
\end{introtheorem}
\begin{introcorollary}\label{B}
For $d=4$, reorder the same four pairs with two positive and two
negative signs into the orders $++--$ and $+-+-$, respectively.
Then
\[
 C_q^{++--}=C_q^{+-+-},\qquad P_q^{++--}-P_q^{+-+-}=-4q .
\]
The two models give equal sums for $d=2,3$.
\end{introcorollary}
The proofs are in Sections~\ref{linear}--\ref{balance}. In Section~\ref{trace},
under a noncollision hypothesis, $(-1)^{d-1}C_q$ is a single
cohomological trace. Section~\ref{dense} proves a coefficient formula
for the projective sum of any matrix of linear forms.

\section{Proof strategy and dependencies}
The finite hypergeometric functions on Grassmannians of Gel'fand,
Graev and Retakh \cite[\S11]{GGR} provide the general character-sum
setting. The cyclic geometry comes from the companion study \cite{Cyc}.
For the coefficient interpretation we use the perspective of
Adolphson and Sperber \cite{AS} and of Varchenko and Zudilin \cite{VZ}.
Our comparison concerns the boundary terms for these two explicit models.
We do not claim priority for the finite-field hypergeometric formalism,
Fourier duality or the general Hasse--Witt coefficient method.
\begin{center}
\begin{tikzpicture}
\node[base] (p) at (-4.95,0) {Projective kernels\\two states};
\node[ext] (t) at (0,0) {Toric fan and covers\\\cite{Cyc}};
\node[base] (h) at (4.95,0) {Finite-field\\power sums};
\node[base] (l) at (-4.95,-2) {Trace formula\\\eqref{PM}};
\node[base] (r) at (0,-2) {Boundary strata\\\eqref{CM}};
\node[main] (g) at (4.95,-2) {Digit matrices\\Theorem~\ref{digit}};
\node[main] (m) at (-4.95,-4) {Theorem~\ref{A} and\\Corollary~\ref{B}};
\node[ext] (e) at (0,-4) {Base change and\\trace formula \cite{Mil}};
\node[main] (z) at (4.95,-4) {Frobenius factors\\Section~\ref{trace}};
\foreach \u/\v in {p/l,t/r,h/g,l/m,r/m,r/z,e/z}
 \draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
Dashed boxes identify external inputs. The two-state calculation and
the boundary count are independent. The transfer to cohomology uses
the geometry of the covers.

\section{The two-state calculation}\label{linear}
For $x,y\in\F_q$ define
$K_i(x,y)=\chi((x-a_i y)(x-b_i y))$. For $x\ne0$ its sum over
nonzero $y$ is $c_i=-1-\epsilon_i$. Indeed the affine sum of
$\chi((z-u)(z-v))$ at two distinct roots is $-1$, by substituting
$(z-u)/(z-v)$ off $v$, and scaling by the leading coefficient
contributes $\epsilon_i$. The omitted zero contributes one.

In the cyclic sum over all $X_i\in\F_q$ the origin contributes zero.
Dividing by $q-1$ gives $P_q$. The part with all coordinates nonzero is
$T_q$, since $z_i=X_{i+1}/X_i$ ranges over the product-one torus
with fibres of size $q-1$. Fix a pattern of zero and nonzero coordinates
containing at least one zero. Starting at a zero, sum along each segment
of consecutive nonzero coordinates. The step from zero contributes
$(q-1)\epsilon_i$, each nonzero to nonzero step contributes $c_i$,
and returning to zero contributes one. This follows by eliminating
variables from the last nonzero coordinate backwards. Consecutive
zeros give zero. Thus the sum over all these patterns is the matrix
trace with the all-nonzero state $\prod c_i$ removed. This proves
\eqref{PM}. Every surviving pattern contributes a
multiple of $q-1$ before division.

For general kernels of the form
$K_i(x,y)=\prod_j\chi_{ij}(x-a_{ij}y)$, with each row nonempty, all characters nontrivial and extended by zero, and $\prod_j\chi_{ij}=1$ for each $i$, the same proof
works over any finite field. Replace $\epsilon_i$ by
$\prod_j\chi_{ij}(-a_{ij})$ and $c_i$ by the sum of $K_i(1,z)$
over the multiplicative group. These two scalars are all that the
projective boundary requires. The quadratic simplification below
uses the additional relation $c_i=-1-\epsilon_i$.

\section{The compact boundary}\label{toric}
Write $Z$ for the product-one closure. For disjoint nonempty subsets
$I,J$ of $[d]=\{1,\dots,d\}$ fix zeros at $I$ and infinities at $J$.
The remaining coordinates are arbitrary elements of $\F_q^\times$.
Indeed the homogenized equation is the equality of the two coordinate
products. Every such stratum is in the closure, as also follows by
taking a one-parameter limit with positive and negative valuations
supported on the indicated sets and adjusting one leading coefficient.

The fan of $Z$ in $\{\sum v_i=0\}\subset\zz^d$ is cut out by the coordinate
orthants. The variety is normal by the hypersurface criterion, since a
singularity needs at least two zeros and two infinities. The cone for
$I,J$ consists of nonnegative linear combinations of $e_i'-e_j'$ for
$i\in I,j\in J$, with $e_i'$ the coordinate vectors. Cutting at positive
mass one gives the product of simplices of dimensions $a-1,b-1$ where
$a=|I|,b=|J|$. Subdivide into chains in the product order, using a
fixed ordering of $[d]$. The subdivision is compatible on faces.
Indeed a point of the product gives two partitions of the unit interval
by cumulative sums. Overlap lengths give its barycentric coordinates
on a chain. Each maximal chain gives the edges of a tree and therefore
a lattice basis by deleting leaves. This constructs the split smooth
toric model $X_d$ over the field. Projectivity follows also by giving
vertex $(i,j)$ height $-ij$ as in \cite{Cyc}.

\begin{lemma}\label{fibre}
Over each rational point of this stratum the fibre has
\[
 D_{a,b}(q)=\sum_{k\ge0}\binom{a-1}k\binom{b-1}k q^k
\]
rational points.
\end{lemma}
\begin{proof}
A chain maps to the relative interior precisely when it uses all rows
and columns. It begins at $(1,1)$ in the induced orders and ends at
$(a,b)$, taking horizontal, vertical and diagonal steps of size one.
If $h$ steps are diagonal it has $a+b-1-h$ vertices. Since the
original cone has dimension $a+b-1$, its orbit fibre is a split torus
of dimension $h$. The map on orbit lattices is the quotient by the
saturated span of a cone inside the saturated span of the larger cone,
so this count holds over each rational base point. Weight each diagonal
step by $q-1$. The generating function for the weighted paths in
variables recording $a-1,b-1$ is
\[
 (1-x-y-(q-1)xy)^{-1}
 =\sum_{k\ge0}\frac{q^kx^ky^k}{(1-x)^{k+1}(1-y)^{k+1}}.
\]
Coefficient extraction proves the lemma.
\end{proof}

The lemma gives for all the character kernels above
\begin{equation}\label{general}
 C_q-T_q=\sum_{I,J}D_{|I|,|J|}(q)
       \prod_{j\in J}\epsilon_j\prod_{l\notin I\cup J}c_l,
\end{equation}
where $T_q,C_q$ use $K_i(1,z)$. This result is invariant under
simultaneous permutation of the data, even though the subdivision uses an order.

For quadratic pairs the coefficient of $q^k$ is the coefficient of
$x^ky^k$ in
\[
\frac{\prod_i(x+\epsilon_i y)-\prod_i(-1+\epsilon_i y)
      -\prod_i(x-\epsilon_i)+\prod_i(-1-\epsilon_i)}{(1+x)(1+y)} .
\]
Assigning index $i$ to $I,J$ or neither has weight
$1+x,\epsilon_i(1+y)$ or $c_i$. The subtractions exclude the empty
sets and division removes one factor of each type. Only $2k\le d-2$
can occur by the lemma. The first product has too high a degree.
Expanding the reciprocal factors in the others gives respectively
$-(-1)^d\sum_{j\le k}e_j$, $-(-1)^d\sum_{j\ge d-k}e_j$ and
$(-1)^d\sum_j e_j$. This proves \eqref{CM}.

\section{Order and signed Tate factors}\label{balance}
Regard $q$ for now as an indeterminate $Q$. Both boundary expressions
are polynomials in $Q$ and the signs, by the pattern calculation.
At $Q=0$ the matrices have a common eigenvector $(1,1)^t$ with
eigenvalues $-\epsilon_i$ and quotient eigenvalues $-1$. The constant
term of \eqref{PM} is therefore
\[
 (-1)^d\left(\prod_i(1+\epsilon_i)-1-\prod_i\epsilon_i\right),
\]
which agrees with \eqref{CM}. This works even with formal variables in
place of signs. In extension degree $r$ every sign becomes $\epsilon_i^r$
by the norm formula. Expanding the difference of the two polynomials
proves Theorem~\ref{A}.
Equivalently, if
$P_{q^r}-C_{q^r}=\sum_{\eta=\pm1,j\ge1}b_{\eta j}(\eta q^j)^r$, then
\[
 \exp\left(\sum_{r\ge1}(P_{q^r}-C_{q^r})\frac{t^r}r\right)
  =\prod_{\eta,j}(1-\eta q^j t)^{-b_{\eta j}} .
\]
These are virtual traces with possibly negative multiplicities.
Identifying individual algebraic cycles would require additional work.

For $d=2,3$ at most one zero contributes in \eqref{PM}, and both
polynomials are constant. For $d=4$ the projective boundary is
\[
 \sum_i\epsilon_i(1+\epsilon_{i+1})(1+\epsilon_{i+2})
    +(q-1)(\epsilon_1\epsilon_3+\epsilon_2\epsilon_4).
\]
The two orders in Corollary~\ref{B} give respectively $-2-2q$
and $-2+2q$, whereas the compact boundary is $-2-2q$ in both.
The torus sum is unchanged by permuting its variables. This proves
Corollary~\ref{B}. In even extension degree the signs are all positive
so the discrepancy between the two orders disappears. The quotient
of their projective character generating functions in the same order
is $(1-qt)^2/(1+qt)^2$.

\section{Weighted projective arrangements and digits}\label{dense}
Let $q=p^r$ be any prime power, $L_j$ any $m$ linear forms in $n$
variables over $\F_q$, and $1\le w_j<q-1$ integers with
$\sum_jw_j=t(q-1)$. Define the reduced projective sum
\[
 S=\sum_{x\in\PP^{n-1}(\F_q)}\prod_{j=1}^mL_j(x)^{w_j}\quad\in\F_q .
\]
These are the reductions of multiplicative characters with the indicated
exponents using Teichm\"uller representatives. We need no transversality
assumption. The forms may even repeat.

Write $w_j=\sum_{a=0}^{r-1}w_{ja}p^a$ in base $p$. Put
$t_0=t$ and $p t_{a+1}=t_a+\sum_jw_{ja}$. These are integers and
$t_r=t$ since $p^a t_a=t+\sum_j(w_j\bmod p^a)$.
Let $\mathcal I_a$ consist of positive $n$-tuples of sum $t_a$.
Define the rectangular matrix
\[
 D_a(u,v)=[x^{pv-u}]\prod_j L_j(x)^{w_{ja}},
 \qquad (u,v)\in\mathcal I_a\times\mathcal I_{a+1},
\]
where a negative exponent gives zero. Superscript $[p^a]$ means
entrywise powering.

\begin{theorem}\label{digit}
In $\F_q$ one has
\begin{equation}\label{digits}
 S=(-1)^{n-1}\tr\big(D_0D_1^{[p]}\cdots D_{r-1}^{[p^{r-1}]}\big).
\end{equation}
An empty index set forces $S=0$. When $t=n$ the initial index
is unique. When moreover $w_j=(q-1)\lambda_j$ with
$0<\lambda_j<1$ and $(p-1)\lambda_j$ integral for each $j$, every
index is unique and
\[
 S=(-1)^{n-1}\operatorname{Norm}_{\F_q/\F_p}
 \left([x_1^{p-1}\cdots x_n^{p-1}]\prod_j L_j(x)^{(p-1)\lambda_j}\right).
\]
\end{theorem}
\begin{proof}
Summing over $\F_q^n$ multiplies $S$ by $q-1$. A one-variable monomial
sum vanishes except at strictly positive multiples of $q-1$, where
it equals $-1$. Thus we need exponents $(q-1)u_0$ for
$u_0\in\mathcal I_0$. In the Frobenius factorization let $k_a$ be
the exponents selected at position $a$ before entrywise powering.
Then $\sum p^ak_a=(q-1)u_0$. The unique intermediate states are
\[
 u_a=p^{-a}\left(u_0+\sum_{b<a}p^b k_b\right).
\]
They are positive integers componentwise by reduction of the exponent
identity modulo $p^a$, with totals $t_a$ and $u_r=u_0$.
Conversely $k_a=p u_{a+1}-u_a$ gives exactly the exponent identity
by telescoping. Summing products of coefficients gives \eqref{digits}.
In the last case all digits equal $(p-1)\lambda_j$, so every $t_a=n$.
The product of the scalar entries is the indicated norm.
\end{proof}

\paragraph{Why the intermediate sizes matter.}
Over $\F_9$ take $n=2$ and weights $(2,2,2,2)$. Then $t_0=1$
and the sum vanishes. For $(6,6,2,2)$ the totals are $2,2,2$.
The weights $(2,2,2,2,2,6)$ give $2,4,2$, with three middle states.
For $L_1,\ldots,L_4=x_1$, $L_5,L_6=x_2$ the product is
$x_1^8x_2^8$ and the reduced sum is $-1$. The first transfer uses
exponents $(8,2)$ and hence the state $(3,1)$.
Keeping just the central state $(2,2)$ would give zero.

\paragraph{Link with the complex period.}
For the cyclic forms $L_{ij}=X_i-a_{ij}X_{i+1}$ assume the weights
$\lambda_{ij}$ sum to one at every $i$ and have denominators dividing
$p-1$. In the coefficient of Theorem~\ref{digit} the total degree
transmitted from $i$ to $i+1$ must equal the incoming degree.
All transmitted degrees therefore have a common value $k$. The scalar is
\[
 H_p=\sum_{k=0}^{p-1}\prod_i [z^k]\prod_j
 (1-a_{ij}z)^{(p-1)\lambda_{ij}} .
\]
For $k<p$ the coefficient of each factor equals that for exponent
$-\lambda_{ij}$ in $\F_q$, since the binomial polynomials through that
degree have denominators prime to $p$. Thus $H_p$ is the first
truncation of the distinguished germ of \cite{Cyc}. In particular with
quadratic pairs put $b_i'=(a_i+b_i)/2$, $c_i'=(a_i-b_i)^2/16$. Since
$(1-a_i z)(1-b_i z)=(1-b_i' z)^2-4c_i'z^2$, the generating function
for $T_k(b,c)=[x^k](x^2+bx+c)^k$ gives
\begin{equation}\label{term}
 C_q\equiv P_q\equiv(-1)^{d-1}\operatorname{Norm}_{\F_q/\F_p}
 \left(\sum_{k=0}^{p-1}\prod_i T_k(b_i',c_i')\right)\pmod p .
\end{equation}
Here the first congruence uses Theorem~\ref{A}. In the general
weighted case with row sums $q-1$ the compact and projective sums
still agree in the residue field, even when the digit matrices
are rectangular. Indeed summing a row polynomial over nonzero $z$
leaves only its extreme coefficients, giving
$c_i\equiv-1-\epsilon_i$ in that field. Apply the formal constant-term
calculation of Section~\ref{balance} to \eqref{general} and the
matrix trace, reducing $q$ to zero. This gives a congruence modulo
the residue characteristic and makes no assertion of divisibility by
$q$ for higher characters.

\paragraph{A symmetry for dense matrices.}
For any $n$-plane $V\subset\F_q^m$ take nontrivial multiplicative
characters $\eta_j$ of trivial product. Write $S(V,\eta)$ for the
projective sum of their product on the coordinates of $V$.
For a nontrivial additive character $\psi$ let
$G(\eta_j)=\sum_x\eta_j(x)\psi(x)$. The Grassmannian duality
of \cite[Proposition~11.9]{GGR} takes the normalization
\[
 S(V,\eta)=q^{n-m}\prod_jG(\eta_j)\, S(V^\perp,\eta^{-1}).
\]
Indeed use $1_V(x)=q^{n-m}\sum_{u\in V^\perp}\psi(u\cdot x)$
before dividing by $q-1$. Every zero coordinate of $u$ kills the sum
and every nonzero coordinate gives the corresponding Gauss factor.
This argument applies to singular configurations as long as the
matrix of the forms has full column rank.

For quadratic pairs the matrix has full rank since each pair recovers
$X_i,X_{i+1}$. Write $u_i,v_i$ for the two dual coordinates in the
$i$th slot and $Y_i=u_i+v_i$. Orthogonality is exactly
$Y_{i+1}=a_i u_i+b_i v_i$. Thus
\[
 u_iv_i=-\frac{a_ib_i}{(a_i-b_i)^2}
       (Y_i-a_i^{-1}Y_{i+1})(Y_i-b_i^{-1}Y_{i+1}) .
\]
Using $G(\chi)^2=q\chi(-1)$ gives $P_q(a,b)=e_dP_q(a^{-1},b^{-1})$.
The Gauss identity follows by writing the two variables as $x,tx$
and summing over $x\ne0$. This relates the same projective
configurations over every extension.

\section{The character factor and two double octics}\label{trace}
Assume henceforth that $\prod_i s_i\ne1$ for every choice
$s_i\in\{a_i,b_i\}$. On $X_d$ pull back the product of the double
covers of the $d$ projective lines branched at $a_i^{-1},b_i^{-1}$,
using the quadratic equations defining $C_q$.
Write $\widetilde X_d$ for this smooth fibre product and $V^j$ for the
part of its geometric $\ell$-adic cohomology where every deck
involution acts by $-1$, with $\ell\ne p,2$.
\begin{proposition}\label{cohom}
With geometric Frobenius $F$, we have
\[
 C_{q^s}=(-1)^{d-1}\tr(F^s\mid V^{d-1}),\qquad
 \dim V^{d-1}=d\binom{d-1}{\lfloor(d-1)/2\rfloor}.
\]
For $d=4$, $\det(1-tF\mid V^3)=\sum_{j=0}^{12}A_jt^j$ satisfies
$A_{6+j}=q^{3j}A_{6-j}$ for $0\le j\le6$.
\end{proposition}
\begin{proof}
On each toric stratum the finite nonzero coordinates at the boundary
are independent, by extending their values using one of the zero
positions to compensate the valuation sum. On the dense torus any
$d-1$ coordinates are independent and all $d$ branch conditions cannot
hold together by hypothesis. Thus branch divisors meet transversely,
also after lifting the parameters to roots of unity of order dividing
$q-1$ in the unramified characteristic-zero ring. Locally each cover
adjoins the square root of an independent parameter times a unit,
or is unramified. This proves smoothness and gives a smooth proper
lift of the full product over the localization of the appropriate
cyclotomic ring at a prime over $p$. The idempotent selecting the
product character commutes with specialization. Smooth proper base
change and comparison \cite{Mil} reduce vanishing outside degree
$d-1$ and the dimension formula to the complex calculation of
\cite{Cyc}, specifically its concentration and Hodge polynomial
arguments. Neither the assertion of irreducibility there nor the
identification of a full geometric monodromy group is needed.

The direct image along the finite map has no positive higher images.
At a rational point the trace on its character stalk is the product
of the local quadratic characters. A branched factor contributes
zero because the involution then fixes the single geometric point.
The trace formula \cite{Mil} proves the first assertion over every
extension. For $d=4$ Poincar\'e duality restricts to a perfect
alternating pairing on $V^3$, since all characters are self-dual and
distinct characters are orthogonal. Frobenius has multiplier $q^3$,
hence determinant $q^{18}$ by taking the sixth exterior power of
the pairing. Its eigenvalues pair as $\lambda,q^3/\lambda$, giving
the displayed equation.
\end{proof}

\begin{corollary}\label{full}
Let $W$ be the smooth double cover of the iteratively blown-up
base obtained by separating the branch components as in \cite{Cyc}.
Put $n=d-1$, $R(t)=\det(1-tF\mid V^n)$ and write
\[
 \sum_{j=0}^{n} b_j u^j =
 \sum_{2k<d}\binom{d}{2k}4^k u^k
       \sum_{h=0}^{d-2k-1}\binom{d-2k-1}{h}^{\!2}u^h .
\]
For the split configurations of this section the full zeta function is
\[
 Z(W,t)=\frac{R(t)^{(-1)^d}}{\prod_{j=0}^{n}(1-q^j t)^{b_j}} .
\]
In particular all permutations of the pencils give the same zeta
function on this model.
\end{corollary}
\begin{proof}
We give a point-count proof to track the field of definition. Write
$Q=q^s$ and $A_b(Q)=\sum_h\binom{b-1}h^2 Q^h$. The split toric
variety $X_b$ has $A_b(Q)$ points. Indeed its orbit sum is
$\sum_\sigma(Q-1)^{b-1-\dim\sigma}$, the reverse of the fan
$h$-polynomial, equal to $A_b$ by the height calculation of
\cite{Cyc} and palindromicity. The case $b=1$ is a point.
An intersection of $j<d$ distinct branch labels from different
pencils is $X_{d-j}$ over the ground field. Fixing these coordinates
leaves a product relation with a nonzero rational constant, absorbed
in one free coordinate. The fan on the remaining coordinates is
the induced staircase fan. Two labels from one pencil or all $d$
pencils give empty intersections.

Blow up one pair of intersecting components at a time. The argument
uses ordinary coordinate charts and works over every odd field.
Normal crossings persist, the chosen pair separates, and eventually
the strict branch components are disjoint. Locally the equation
$w^2=x_1x_2 f$ becomes $(w/x_1)^2=(x_2/x_1)f$ on the first chart.
Over a rational point of the centre the new reduced fibre is a
projective line if another branch passes through it. Otherwise it
is a double cover of the exceptional line branched at the two rational
directions, again a rational projective line by the displayed equation.
Thus both the cover and its base acquire exactly $Q$ points per
rational centre point. Their difference stays $C_Q$.

Write $N_S$ for the number of points on the current intersection
indexed by a set $S$ of branch labels, including the entire base
for $S=\varnothing$. When the chosen pair is $P$, terms containing
$P$ disappear. Terms meeting $P$ once are unchanged by blowing up a
Cartier divisor. For $S$ disjoint from $P$ one gains $Q N_{S\cup P}$
by the codimension-two blowup. Thus
$\sum_{|S|\ {\rm even}}Q^{|S|/2}N_S$ is constant throughout and ends
as the count on the final base. Evaluating initially gives precisely
$\sum b_j Q^j$. Add $C_Q$ and exponentiate the resulting counts
with weights $t^s/s$. Permutation invariance follows from
\eqref{general} and the symmetry of $T_Q$.
\end{proof}

\paragraph{Characters of higher order.}
The trace interpretation also applies to the more general
\eqref{general} with $r_i$ distinct nonzero slopes in row $i$,
no transversal product one and nontrivial characters of row product
one. Use the norm to extend the characters to every $\F_{q^s}$.
Choose a common identification of roots of unity of order dividing
$q-1$ in the field with their characteristic-zero lifts. Write
$\chi_{ij}(x)$ as the lift of $x^{(q-1)\lambda_{ij}}$, with
$0<\lambda_{ij}<1$. The row sums are integral. For $l_i$ the least
common denominator in that row, normalize the cover given by
\[
 y_i^{l_i}=\prod_j(1-a_{ij}z_i)^{l_i\lambda_{ij}} .
\]
Locally, after extracting roots of units in an \'etale chart,
normalization replaces a branch coordinate by its root of order
the reduced denominator. The other sheets are disjoint. At infinity
use $y_i/z_i^{\sum_j\lambda_{ij}}$. Thus the lift and comparison
argument of Proposition~\ref{cohom} applies to this product of covers,
taking $\ell$ prime to $p\prod l_i$. Select the summand where deck
pullback by $(\zeta_i)$ acts by the lift of $\prod_i\zeta_i$.
On an unbranched fibre geometric Frobenius on functions acts by
precomposition with the point map raising coordinates to $Q$.
Here $y_i^Q/y_i$ is the product of the corresponding residue
powers, giving precisely the prescribed character after lifting.
The chart at infinity gives $\epsilon_i$, and nontrivial inertia
kills the selected stalk at every branch. Consequently
$(-1)^{d-1}C_Q$ is the trace on the single middle character space,
of dimension
\[
 \sum_{J\subsetneq[d]} (d-|J|)
 \binom{d-|J|-1}{\lfloor(d-|J|-1)/2\rfloor}\prod_{i\in J}(r_i-2)
\]
by the concentration and rank calculation of \cite{Cyc}. This argument
needs no assertion about generation by a scalar period. For higher
orders it is the inverse character that pairs with the chosen one.
A functional equation within a single summand would need
additional symmetry.

For clarity, the row sums here can exceed one, unlike those for the
distinguished germ of \cite{Cyc}. After lifting, the concentration
argument of that paper still applies. The proof uses nontrivial local
monodromy along each branch component, smallness over the affine
complement in the product-one closure, and Artin vanishing. The
dimension is independent of the nontrivial local monodromies. Indeed,
write $U$ for the complement of the branch divisors in the complex
$X_d$. The selected rank-one system $L$ there satisfies
$\chi_c(U,L)=\chi_c(U)$ by cellular decomposition. Inclusion-exclusion
with the same intersections as in Corollary~\ref{full} gives
\[
 \dim H_c^{d-1}(U,L)=
 \sum_{I\subsetneq[d]}(-1)^{d-1-|I|}
       \prod_{i\in I}r_i\,A_{d-|I|}(1).
\]
Expanding $r_i=2+(r_i-2)$, a fixed set $J$ of second terms leaves
the quadratic-pair calculation for $d-|J|$ pencils (value one for a
single pencil). This proves the asserted dimension without extending
any Hodge polynomial or generation statement to higher row sums.

\subsection{What changes for higher row degrees}
The compact character has an exact local factor in every row
degree treated above. Its boundary correction can itself acquire
a curve factor. This gives a sharp distinction between the
quadratic conclusion in Theorem~\ref{A} and its weighted
two-state calculation.

\begin{proposition}\label{rowcurve}
Let $L_i$ be the selected character in $H^1$ of the smooth
normalized cyclic row cover of $\PP^1$ in the preceding construction.
Then $\dim L_i=r_i-2$, and for the norm-extended characters
\[
 c_i(q^s)=-1-\epsilon_i^s-\tr(F^s\mid L_i).
\]
In particular for three rows, with indices read cyclically,
\[
 P_{q^s}-C_{q^s}
     =\sum_{i=1}^3\epsilon_i^s\tr(F^s\mid L_{i-1}).
\]
\end{proposition}
\begin{proof}
The row cover is geometrically connected. Indeed the inertia
generators have exponents $l_i\lambda_{ij}$ modulo $l_i$ and
these generate the cyclic group by minimality of $l_i$.
The selected nontrivial character consequently has no $H^0$ or
$H^2$. On the complement of the $r_i$ branch points its local
system has rank one and has no invariant stalks at the deleted
points. The Euler characteristic is $2-r_i$ by the same tame
lifting and cellular argument as above. This proves the dimension.
The trace formula on $\PP^1$ includes the terms $1,\epsilon_i^s$
at zero and infinity in addition to the affine torus sum $c_i$.
Its cohomological sign is negative, giving the first formula.

Abbreviate $u_i=\epsilon_i^s$. A nonzero contribution to the
projective boundary in three slots has exactly one zero, so
$P-T=\sum_i u_i c_{i+1}$. In \eqref{general} the two one-element
sets leave a choice of free slot, giving
$\sum_i u_i(c_{i+1}+c_{i-1})$. If no slot is free the terms are
$\sum_i u_i+\sum_i u_i u_{i-1}$. Subtracting gives
$-\sum_i u_i(c_{i-1}+1+u_{i-1})$, as claimed.
\end{proof}

For example over $\F_{11}$ take quadratic characters on the
three rows $(2,4,5,7),(1,2),(1,2)$, now allowing four branch
points in the first row. None of $2,4,5,7$ is an inverse of
$1,2,4$, so there is no forbidden product. The first row has
$\epsilon_1=\chi(280)=1$ and its affine torus sum is $2$
by direct evaluation. Its curve trace is $-4$. Since
$\chi(2)=-1$ the difference $P_{11}-C_{11}$ is $4$,
which is not divisible by $11$.

\paragraph{Reconstructing all coefficients.}
Let $N$ be the preceding character dimension and $n=d-1$.
For each $1\le s\le N$ compute $T_{q^s}$ by cyclic convolution
of the row kernels indexed by powers of a multiplicative
generator. Use \eqref{general} and Proposition~\ref{rowcurve} to
obtain $C_{q^s}$. Then the coefficients of
$R_\chi(t)=\det(1-tF\mid V_\chi^n)$ are specified by
\[
 A_0=1,\qquad j A_j=(-1)^{n+1}\sum_{s=1}^j
                                  A_{j-s}C_{q^s}.
\]
Indeed the logarithmic derivative has coefficients equal to the
negated power traces. For the inverse character the eigenvalues
are $q^n/\alpha$ as $\alpha$ runs through those of the original
character, by duality. Thus
\[
 R_{\chi^{-1}}(t)=\frac{(q^n t)^N}{A_N}
                             R_\chi(1/(q^n t)).
\]
This specifies a paired functional equation even when the
characters differ. It determines the entire selected polynomial
from actual extension sums. Reducing the digit matrices modulo
$p$ alone cannot implement this reconstruction. For reciprocal
quadratic pairs the norm-torus calculation of \cite{Rec} resolves
the two involution characters separately. The comparison with
tree periods in \cite{Tree} concerns only the smaller one after
twist. The full zeta function in Corollary~\ref{full} is that of
the resolved cyclic double cover in its stated split setting.

\paragraph{Two complete local zeta functions.}
For $d=4$ the denominator in Corollary~\ref{full} is
$(1-t)(1-qt)^{33}(1-q^2t)^{33}(1-q^3t)$. It remains to give $R(t)$.

Take respectively over $\F_7,\F_{11}$ the lists
\[
 ((1,3),(1,3),(1,3),(3,2)),\quad
 ((1,2),(1,2),(1,4),(2,5)).
\]
In powers of the generators $3,2$, the selected products have
exponents in $[1,5]$ and $[1,8]$, respectively. Both are admissible.
For clarity the following are the traces of $F^s$ on $V^3$, including
the minus sign in the proposition.

\begin{center}
\begin{tabular}{rrr}\toprule
$s$ & $q=7$ & $q=11$\\\midrule
1 & 0 & 12\\
2 & $-2324$ & $-1044$\\
3 & 0 & 10836\\
4 & 558796 & 1569580\\
5 & 0 & $-174740708$\\
6 & $-452544596$ & $-16412594868$\\\bottomrule
\end{tabular}
\end{center}
Here is a finite procedure for the table. Write $Q=q^s$, choose
a primitive element $g$ of $\F_Q$ and form integer polynomials
\[
 R_i(z)=\sum_{j=0}^{Q-2}\chi_Q((1-a_i g^j)(1-b_i g^j))z^j .
\]
The constant coefficient of $\prod R_i$ modulo $z^{Q-1}-1$ is $T_Q$,
by the exponent constraint. Add \eqref{CM} with the signs raised to
power $s$, then negate. In the first row for $7$, $T_7=-40$ while
the boundary contributes $40$. The supplied program reports both
contributions for each row. With $A_0=1$ the rule
$jA_j=-\sum_{i=1}^j A_{j-i}\tr(F^i)$ now gives the first six
coefficients. At $7$ the polynomial is
\[
 (1+343t^2)^4(1-210t^2+117649t^4).
\]
At $11$ its first half, including the middle, is
\[
 1-12t+594t^2-10164t^3-174361t^4+35724040t^5+2147131932t^6.
\]
The remaining coefficients are specified in Proposition~\ref{cohom}.
These numerators determine both local zeta functions. Arithmetic modularity of such factors
would require additional arguments.

\par\smallskip\noindent\textbf{Open question.}\enspace Which collision strata admit a trace formula after
separating their new boundary contributions? The reciprocal
case of the companion study on hyperplane periods resolves
the boundary under a smooth torus hypothesis. A torus
singularity requires an additional local computation.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/IX/}. The principal entry points are \path{Code/IX/code/IX_check.cpp}, \path{Code/IX/code/digits.py}, \path{Code/IX/code/gpu.py}, \path{Code/IX/code/test_trace.py}, \path{Code/IX/code/zeta.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The CPU program \texttt{zeta.py} uses integer polynomial multiplication
and an explicit enumeration of powers in a finite field. It verifies
that each generator traverses every nonzero element. The largest final
dot product is bounded absolutely by $(11^6-1)^3<2^{63}$. Intermediate
polynomial products use arbitrary precision. The reduction of each
trace agrees with \eqref{term}. The computations use Python 3.12,
NumPy and python-flint 0.9.0.

As an independent check on the boundary formulas,
\texttt{gpu.py} sums over projective representatives with leading
nonzero coordinate one. Four inputs at each of the 51 primes from
$7$ to $251$ give $751095568$ representatives on a GeForce RTX 3050
Laptop GPU. PrimeLabCUDA 2.0.0 supplies primes and a separate CUDA
kernel performs enumeration. The CPU program \texttt{test\_trace.py}
uses trial division, convolution and the two-state formula and agrees
on all 204 inputs. Some test arrangements allow collisions, which are
permitted in Theorem~\ref{A}. A further 936 tests compare the stratum
count with the elementary symmetric expression, and 1080 test the
cyclic specialization of \eqref{digits}. The program \texttt{digits.py} compares the rectangular
matrices with direct projective enumeration over four extension
fields and checks the example with three intermediate states.
Independent integer convolutions in \texttt{IX\_check.cpp}
recover all twelve extension traces. These tests do not certify
the cohomological assertions.

\section*{Provenance}
This working manuscript and its verification programs were developed
with OpenAI assistance. The arguments and comparisons with the
literature remain subject to independent author review.

\end{document}